\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,headheight=15pt,headsep=7mm,footskip=13mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,tabularx,array,enumitem,xcolor,fancyhdr,titlesec,placeins,tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage{algorithm}
\usepackage[noend]{algpseudocode}
\usepackage{needspace}
\algrenewcommand\algorithmicindent{1.25em}
\usepackage[font=small,labelfont=bf,labelsep=period,skip=4pt,hypcap=true]{caption}
\definecolor{ink}{HTML}{123752}
\definecolor{accent}{HTML}{08645D}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=accent,urlcolor=accent,
pdfauthor={Yiping Liu},
pdftitle={Two-Server Private Information Retrieval with Polylogarithmic Communication and Nearly Linear Server Time},
pdfkeywords={Information-theoretic PIR, two servers, linear answers, server computation}]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\setlist{leftmargin=1.65em,itemsep=2pt,topsep=4pt}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.7em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{.8em}{}
\titlespacing*{\section}{0pt}{2.4ex plus .8ex}{1.2ex}
\titlespacing*{\subsection}{0pt}{2ex plus .5ex}{.7ex}
\titlespacing*{\paragraph}{0pt}{1.5ex plus .4ex}{.7em}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\newcommand{\F}{\mathbb F_2}

\newcommand{\K}{\mathcal K}
\newcommand{\eps}{\varepsilon}
\newcommand{\coef}[1]{[\,#1\,]}
\newcommand{\cc}{\mathbf c}
\newcommand{\zz}{\mathbf Z}
\newcommand{\vv}{\mathbf V}
\newcommand{\code}[1]{{\small\ttfamily #1}}
\newcommand{\artifacturl}{https://github.com/He-Ren/DPF-PIR/tree/main/two-server-polylog-pir}
\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{17.6}{21}\selectfont\bfseries\color{ink}
Two-Server Private Information Retrieval\\[2pt]
with Polylogarithmic Communication\\[2pt]
and Nearly Linear Server Time\par}
\vspace{7pt}
{\large\bfseries Yiping Liu\par}
\vspace{2pt}
Tsinghua University\par
{\small\href{mailto:liu-yp23@mails.tsinghua.edu.cn}{\texttt{liu-yp23@mails.tsinghua.edu.cn}}\par}
\vspace{4pt}
{\small 3 January 2027%
  \renewcommand{\thefootnote}{}%
  \footnote{\hangindent=1.8em\relax Lean~4 proofs and experimental code are available at\newline
    \href{\artifacturl}{\texttt{\artifacturl}}.}%
  \addtocounter{footnote}{-1}}\par
\vspace{2pt}
{\small\itshape Predominantly AI-generated work\par}
\end{center}
\begingroup
\setlength{\topsep}{5pt}
\begin{abstract}
For every fixed $0<\eps\le 1$, we give a one-round two-server protocol for
information-theoretic private information retrieval on an $N$-bit database.
Each server uses $O_\eps(N^{1+\eps})$ bit operations without database
preprocessing. Total communication and client time are
$(1+\log N)^{O(1/\eps)}$. Correctness and privacy against either server
are perfect. The replies are binary linear functions of the database.

Expanding each database bit's contribution separately can make the
answers expensive to compute. We apply Bogner's sequential cancellation
to the entire database, one address block at a time. Each server sums
over the old index of a block as soon as it has computed the new one.
A fixed polynomial substitution lets the servers combine contributions
from all stages using one coefficient index per block. This keeps the
communication exponent linear in the number of blocks.
\end{abstract}
\endgroup
\section{Introduction}\label{sec:intro}
Two servers store the same $N$-bit string. A client wants one bit while
hiding its position from either server~\cite{CGKS}. A short description of
the two answers need not give a fast algorithm for computing them. Even
a binary linear answer can be expensive if computing the coefficient of
each database bit requires a separate large expansion.

Let $n=\lceil\log_2 N\rceil$, where $N\ge 2$. Pad the database with zeros
and regard it as a function $D:\F^n\to\F$. The client knows an address
$x$ and uses fresh private coins. It sends both queries before receiving
either answer. The servers do not communicate. We count all four messages
in bits and include all local work, including generating the queries and
decoding the answers. All logarithms are binary.

\begin{theorem}\label{thm:main}
For every fixed $0<\eps\le 1$ there is a one-round two-server PIR protocol
with perfect correctness and perfect privacy against either server.
The client uses $(n+1)^{O(1/\eps)}$ bit operations and the total
communication is $(n+1)^{O(1/\eps)}$ bits. Each server uses
$O_\eps(N^{1+\eps})$ bit operations without database preprocessing.
For fixed queries the answers are linear in the database, and for fixed
client coins and address the decoder is linear in the answers.
\end{theorem}

\begingroup
\setlength{\intextsep}{7pt}
\begin{table}[!ht]
\centering
\caption{Two-server guarantees without database preprocessing. Time is for a
complete answer. The bounds in the last row hold for each fixed $\eps$.}
\label{tab:comparison}
\small\renewcommand{\arraystretch}{1.10}
\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcc@{}}
\toprule
Construction & Total communication & Time per server\\
\midrule
Bogner~\cite[Lemma~3]{Bog} & $O(n^{13})$ & Unrestricted\\
Bogner~\cite[Theorem~1]{Bog} & $O(n^6\log^4 n)$ & Unrestricted\\
Zyskind~\cite[Theorem~A.1]{Zys} & $2^{O((\log n)^2)}$ & $N^{1+o(1)}$\\
\textbf{This work} (\cref{thm:main}) & $(n+1)^{O(1/\eps)}$ & $O_\eps(N^{1+\eps})$\\
\bottomrule
\end{tabular*}
\end{table}
\endgroup

\paragraph{Relation to earlier constructions.}
Dvir and Gopi~\cite{DG} obtained two-server communication
$2^{O(\sqrt{\log N\log\log N})}$. Ragavan~\cite[Theorem~1.1]{Rag}
and Ball, Podolskii and Prior~\cite[Theorem~22]{BPP} independently
reduced it to $2^{O((\log\log N)^2)}$ bits.

Bogner~\cite[Sections~2--3]{Bog} gives the row representation, a rule for
multiplying by a mask bit, and sequential cancellation. We use the
unit-step version underlying his Lemma~3. His smaller communication
bound in Theorem~1 uses additional ideas. Our local change of variables
in Section~\ref{sec:answers} lets the client compute the weights for
each reply from the opposite query alone.

Zyskind~\cite[Sections~5.1--5.3]{Zys} uses block queries and delayed
expansion to bound the cost of a unit answer. His Appendix~A achieves
the third row of \cref{tab:comparison} with a single family. Our method
processes the whole database together. It gives no subpolynomial bound
on evaluating a single unit database. Taking $\eps$ to zero as $N$ grows
would also change the exponent in our communication bound.

\paragraph{The computational issue.}
Write $z=x+a$, where $a$ is uniform. Expanding $D(z+a)$ at once can
be costly. For $D(u)=\prod_i(1+u_i)$ the formal expansion has $3^n$
distinct monomials, since each index contributes $1$, $z_i$ or $a_i$.
Since $2^n$ lies in $[N,2N)$, this gives $3^n=\Theta(N^{\log_2 3})$ terms,
where $\log_2 3\approx 1.585$. Listing them would exceed our target
for $\eps<\log_2 3-1$. This observation applies only to the explicit expansion.

\subsection{A block parameter and a fixed substitution}
Split the address into $t$ consecutive nonempty blocks, with $1\le t\le n$,
lengths $r_k\in\{\lfloor n/t\rfloor,\lceil n/t\rceil\}$ and
$b=\lceil n/t\rceil$. Denote the set of global bit positions in block $k$
by $I_k$. Blocks use indices $1,\ldots,t$ and bits start at zero. We write
$x^{(k)}$ for the $k$th block. The true argument of the current table is
\[
 Y_s=(z^{(1)},\ldots,z^{(s)},x^{(s+1)},\ldots,x^{(t)}),
 \qquad 0\le s\le t .
\]
Alice receives $z$ and Bob receives $a$. Typically neither knows $Y_s$.
Each can nevertheless store a table on \emph{every} candidate input $u$.
At stage $s$ a difference expansion in just the coordinates of $I_s$
moves the true argument from $Y_{s-1}$ to $Y_s$.
We encode a block $y$ by the polynomial $U_y(Z)=\sum_i y_iZ^i$.
In \cref{fig:switch}, $V_k$ stands for the encoding of the original
block $x^{(k)}$ in the variable $Z_k$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.38cm,y=.69cm,font=\small,
 cell/.style={minimum width=1.35cm,minimum height=.64cm,inner sep=0pt},
 old/.style={cell,draw=ink!70,fill=ink!5},
 new/.style={cell,draw=accent,fill=accent!10}]
\foreach \i in {0,...,3}{
  \node[anchor=east] at (-.58,-\i) {$Y_{\i}$};
  \foreach \j in {1,...,3}{
    \ifnum\j>\i \node[old] at (\j-1,-\i) {$x^{(\j)}$};
    \else \node[new] at (\j-1,-\i) {$z^{(\j)}$}; \fi}}
\draw[-{Latex},ink,thick] (2.72,-1.48)--(3.45,-1.48);
\node[anchor=west,align=left,text width=6.15cm] at (3.58,-1.5)
 {At every stage the substitution is\\[2pt]
  $V_k\mapsto U_{x^{(k)}}(Z_k)$ for all $k$.\\[4pt]
  A switch changes how the servers\\form subsequent factors.};
\end{tikzpicture}
\caption{Each step replaces one block of $x$ by the corresponding block
of $z=x+a$. The variable $V_k$ always represents the original encoding
$\sum_i x^{(k)}_i Z_k^i$, even after block $k$ switches.}
\label{fig:switch}
\end{figure}

For each block there are only two possible true values. We use independent
query rows for those two values, and one polynomial variable pair for
their combined product. Alice knows $z^{(k)}$ once the query arrives.
Bob can represent its encoding by adding the encoding of $a^{(k)}$ to
a variable representing $x^{(k)}$. This observation permits a single
coefficient extraction per block, including on products containing factors
from both sides of the switch. A separate polynomial encoding of the
entire share $a$ carries a single weight across stages.

The second ingredient is a local contraction. Once a candidate output
block is fixed, all factors generated by input positions of that block can
be evaluated locally. Summing over the old block before moving on leaves
exactly $n$ bits indexing the partially converted table.

\Needspace{10\baselineskip}
\begin{theorem}\label{thm:trade}
For the above partition put $d_k=nr_k$ and
$R=\prod_{k=1}^t(d_k+1)(r_kd_k+1)$. The protocol has
$O(n^{13})$ upload bits and at most
$\big(1+(n+1)(n^2+1)\big)R$ download bits.
The client uses $(n+1)^{O(t)}$ bit operations. Each server uses at most
\[
  2^{n+2b}(n+1)^{O(t)}\ \text{bit operations and}\
  2^{n+b}(n+1)^{O(t)}\ \text{bits of space}.
\]
All constants implicit in the exponents are absolute.
\end{theorem}

\FloatBarrier
\paragraph{Organization.}
Section~\ref{sec:rows} constructs the queries and Section~\ref{sec:cancel} shows
how to eliminate one share bit. Section~\ref{sec:schedule} gives the protocol
and proves correctness. Section~\ref{sec:cost} analyzes the blockwise
algorithm. Section~\ref{sec:scope} describes the Lean proofs and their scope.

\section{Queries and a common coefficient index}\label{sec:rows}
Two kinds of information must survive a block switch.
The polynomial $W(T)$ encodes Bob's entire share, so a single coefficient
of a power of $W$ tracks the weight carried from one stage to the next.
Within block $k$, the mask space $\K_k$ lets the servers absorb a raw
mask bit into a polynomial coefficient without learning the secret block.
Both servers can then extend the same product using their own query rows.

All arithmetic is over $\F$. We take out-of-range coefficients to be
zero and zeroth powers to be one. The following version of
\cite[Section~2]{Bog} uses an explicit system of linear equations for the
mask space. This lets the client generate a basis without enumerating
the $2^{r_k}$ possible addresses of a block.

\subsection{Global weights and local rows}
The client draws $a$ uniformly from $\F^n$ and sets $z=x+a$. Define
\[
 W(T)=\sum_{i=0}^{n-1}a_iT^i,\qquad
 A_{e,v}=\coef{T^v}W^e,\quad 0\le e\le n,\quad 0\le v\le n^2 .
\]
Let $Q$ be the least power of two strictly greater than $n^2$ and put
$E_0=Q+n$. For every row label $\rho=(p,j)$ with $1\le p\le E_0$ and
$0\le j\le nE_0$ put $p_\rho(a)=\coef{T^j}W^p$.
These definitions always refer to global bit positions.

Fix a block $k$ and temporarily write $r=r_k$, $d=d_k$ and $Z=Z_k$.
Let $M=M_k$ be the least power of two strictly greater than $rd$.
For $y\in\F^r$ put $U_y(Z)=\sum_{i=0}^{r-1}y_iZ^i$.
A row $w$ consists of $r$ raw bits $w_i$ and, for every
$0\le q<M$ and $0\le \ell\le rM$, a bit $P_{q\ell}[w]$ and a
polynomial $Q_{q\ell}[w](Z)$ of degree less than $r$. Write
\[
 P_q[w]=\sum_\ell Z^\ell P_{q\ell}[w],\qquad
 Q_q[w]=\sum_\ell Z^\ell Q_{q\ell}[w].
\]
Define $\K_k$ by the following linear equations on the row.
\begin{equation}\label{eq:space}
 P_0[w]=0,\qquad Q_q[w]=P_{q+1}[w]\ (q+1<M),\qquad
 Q_{M-1}[w]=\sum_{i=0}^{r-1}w_i Z^{Mi}.
\end{equation}
Define a vector $L(y)$ by taking the raw bits to be $y_i$ and setting
\[
 P_{q\ell}[L(y)]=\coef{Z^\ell}U_y^q,\qquad
 Q_{q\ell}[L(y)]=U_y P_{q\ell}[L(y)] .
\]
The column range contains all coefficients of $U_y^q$. Thus
$P_q[L(y)]=U_y^q$ and $Q_q[L(y)]=U_y^{q+1}$.
The initial polynomial $P_0[L(y)]$ is always one, while
$U_y^M=\sum_i y_i Z^{Mi}$ by repeated squaring. Consequently
$L(y)+L(0)\in\K_k$.

\paragraph{The messages.}
For each block $k$, each of two types $0,1$, and every $\rho$, use
a fresh independent uniform row $B\in\K_k$. The true value $y$ for
type $0$ is $x^{(k)}$ and for type $1$ it is $z^{(k)}$. Alice receives
$z$ and all the $B$ rows. Bob receives $a$ and the corresponding rows
\[
 \widehat C=B+p_\rho(a)(L(y)+L(0)).
\]
He locally computes $C=\widehat C+p_\rho(a)L(0)=B+p_\rho(a)L(y)$.
Only $\widehat C$ is transmitted to Bob. The two types use distinct
randomness even when their true values coincide. The same rows serve
every use of their label and type. No further client messages are needed.

\begin{lemma}\label{lem:privacy}
The distribution of either complete query is independent of the address.
\end{lemma}
\begin{proof}
Alice sees a uniform share and independent uniform rows. Conditional on
$x,a$, Bob's list of rows is a fixed translation of the uniform distribution
on the product of the spaces $\K_k$, with one copy per type and label.
The translation belongs to that product by \eqref{eq:space}. Its output
therefore has the same conditional distribution for every $x,a$. Bob's
share $a$ is uniform. All subsequent computations at either server use
only its query and the database.
\end{proof}

\subsection{Absorbing one raw coordinate}
For a formal variable $V$ define
$S_{q\ell}(w;Z,V)=Q_{q\ell}[w](Z)+V P_{q\ell}[w]$.
We suppress $Z$ when the block is clear. The identity
$S_{q\ell}(L(y);U_y)=0$ gives
\begin{equation}\label{eq:same}
 S_{q\ell}(B;U_y)=S_{q\ell}(C;U_y).
\end{equation}
For $w\in\K_k$ and any $y$, \eqref{eq:space} gives
\begin{equation}\label{eq:tele}
 \sum_{q,\ell}Z^\ell U_y^{M-1-q} S_{q\ell}(w;U_y)
 =\sum_{i=0}^{r-1}w_i Z^{Mi}.
\end{equation}
Indeed, summing over $\ell$ leaves the terms
$U_y^{M-1-q}(Q_q[w]+U_yP_q[w])$. Consecutive terms cancel except
for the initial zero and the final $Q_{M-1}[w]$.

\begin{lemma}[Absorption]\label{lem:absorb}
Let $H$ be a polynomial in $Z$, possibly with other indeterminates in
its coefficient ring. Suppose $H$ and each $H S_{q\ell}(B;U_y)$ have
$Z$-degree less than $M$. For $0\le c<M$ and $0\le i<r$,
\begin{equation}\label{eq:absorb}
 B_i\coef{Z^c}H=
 \sum_{q,\ell,\,0\le c'<M}
 \coef{Z^{Mi+c-\ell-c'}}U_y^{M-1-q}
 \cdot\coef{Z^{c'}}\big(H S_{q\ell}(B;U_y)\big).
\end{equation}
The second factor on the right is unchanged if $B$ is replaced by $C$.
\end{lemma}
\begin{proof}
Multiply \eqref{eq:tele} for $w=B$ by $H$ and extract degree $Mi+c$.
The shifted copies of $H$ occupy disjoint intervals of length $M$.
On the left expand by convolution, using the second degree bound to
truncate at $c'<M$. Apply \eqref{eq:same} to the new factor.
\end{proof}

\subsection{Keeping old factors across a switch}\label{sec:fixed}
Each server stores formal polynomials in the $t$ pairs $(Z_k,V_k)$.
Throughout the computation let $\Theta$ fix all $Z_k$ and substitute
\begin{equation}\label{eq:theta}
             V_k\longmapsto U_{x^{(k)}}(Z_k).
\end{equation}
This map is used in the proof and in decoding. For a new factor in
block $k$ the servers take the row type dictated by $Y_s$. The table
below omits $q,\ell$ and the block superscripts on $x,z,a$.
\begin{center}
\small\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}llcc@{}}
\toprule
Condition & True value & Alice multiplies by & Bob multiplies by\\
\midrule
$k>s$ & $x$ & $S(B;V_k)$ & $S(C;V_k)$\\
$k\le s$ & $z$ & $S(B;U_z)$ & $S(C;V_k+U_a)$\\
\bottomrule
\end{tabular*}
\end{center}
These are local operations. After \eqref{eq:theta} the two factors in
each row agree by \eqref{eq:same} and $U_z=U_x+U_a$. Hence products
of the respective factors agree after substitution, including arbitrary
mixtures of the two types.

For a formal monomial $Z_k^hV_k^j$ use weight $h+r_kj$. Each new
factor has weight at most $r_k$. After at most $d_k$ factors the weight
is at most $r_kd_k<M_k$, which also bounds the degree after substitution.
This verifies the degree conditions of \cref{lem:absorb} whenever one
more factor fits in the budget. We prove the budget in \cref{sec:schedule}.

The old product $H$ in \cref{lem:absorb} can depend on any earlier
address. The proof used only its degree. We therefore carry a single
index $c_k$ through all stages and replace it by $c'$ on every application
of \eqref{eq:absorb}. We never reset it at a switch. This constructs a
single product from the start. Multiplying separately extracted
coefficients and then adding their indices would in general be invalid.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
\textbf{Notation} & \textbf{Meaning and range}\\
\midrule
$n,t,b$ & Address length, number of blocks, maximum length $\lceil n/t\rceil$.\\
$I_k,r_k,d_k$ & Positions in block $k$, their count $r_k$, factor budget $nr_k$.\\
$a,z,Y_s$ & Bob's share, Alice's share $x+a$, address after $s$ switches.\\
$W,A_{e,v}$ & Encoding of $a$ and weight $\coef{T^v}W^e$.\\
$Q,E_0$ & Least power of two above $n^2$ and maximum row power $Q+n$.\\
$U_y,Z_k,V_k$ & Block encoding, block variable, placeholder for $U_{x^{(k)}}(Z_k)$.\\
$M_k,c_k$ & Least power of two above $r_kd_k$ and index $0\le c_k<M_k$.\\
$\K_k,B,\widehat C,C$ & Mask space, Alice's row, Bob's received row and his local row.\\
$\Theta,\Lambda_{\cc}$ & Fixed substitution and extraction of coefficient $\zz^{\cc}$ after substitution.\\
$\sigma,\gamma$ & Stage state $(e,v,\cc)$ and the extended state used within a scan.\\
\bottomrule
\end{tabularx}
\end{center}

\section{Sequential cancellation}\label{sec:cancel}
The goal is to eliminate one selected bit $a_i$ from a weighted term.
Bob can either finish a contribution locally or leave a correction
whose weight has low degree and whose other factors are address bits
or raw row entries. We specialize Bogner's recurrence~\cite[Section~3,
equations (17)--(22)]{Bog} to unit steps~\cite[Section~3.3]{Bog} and distinguish these two stopping rules
because they require different output indices.

Suppose a term contains $a_i A_{e,v}$. The global bit $i$ may belong
to any block. Since $\deg W^e\le n^2<Q$ and $v<Q$,
\begin{equation}\label{eq:raise}
 a_i A_{e,v}=\coef{T^{\tau}}W^E,\qquad
 \tau=Qi+v,\qquad E=Q+e\le E_0 .
\end{equation}
Indeed $W^Q=\sum_i a_iT^{Qi}$. This operation consumes the previous
weight together with one share bit.

Fix $s$ and write $y=Y_s$. For a global position $h\in I_k$ let
$\bar h$ be its index within the block. Select the rows of block $k$
and type $\mathbf 1_{\{k\le s\}}$. Put
\[
 X_{h,0}=y_h,\qquad \widehat X_{h,0}=0,\qquad
 X_{h,p}=\sum_j B_{(p,j),\bar h}T^j,\qquad
 \widehat X_{h,p}=\sum_j C_{(p,j),\bar h}T^j\quad (1\le p\le E_0).
\]
The raw coordinates imply $\widehat X_{h,p}=X_{h,p}+y_h W^p$ for
$0\le p\le E_0$, including $p=0$. Thus
\begin{equation}\label{eq:bracket}
 WX_{h,p}+X_{h,p+1}=W\widehat X_{h,p}+\widehat X_{h,p+1}\quad(p<E_0).
\end{equation}

\Needspace{10\baselineskip}
\begin{lemma}[Two stopping rules]\label{lem:two}
Let $S$ be an ordered subset of the $n$ positions and
$y^S=\prod_{h\in S}y_h$. The coefficient
$\coef{T^\tau}(W^E y^S)$ is a sum of a bit computable by Bob and
correction terms. Every correction is a product of
\begin{enumerate}[label=(\roman*)]
\item one $A_{e',v'}$ with $0\le e'<|S|$ and $0\le v'\le n^2$, and
\item at most one entry per $h\in S$, either $y_h$ or a raw bit of
a row $B$ in the block containing $h$.
\end{enumerate}
The order may be chosen to scan blocks consecutively. An empty $S$
has no correction.
\end{lemma}
\begin{proof}
Start with remaining exponent $g=E$ and row index $p=0$ at the
first position. For $g>0$ and first remaining position $h$, let $S'$
be the set of remaining positions after $h$. Use
\begin{equation}\label{eq:recur}
 W^g X_{h,p}y^{S'} =
 (WX_{h,p}+X_{h,p+1})W^{g-1}y^{S'}+
 W^{g-1}X_{h,p+1}y^{S'} .
\end{equation}
The two copies of the last summand cancel in characteristic two.
In the first branch remove $h$ and start the next position at $p=0$.
In the second stay at $h$ and increment $p$. Both branches decrease
$g$ and preserve $p+g\le E$, so all rows exist.

If no positions remain, use \eqref{eq:bracket} in all removed factors
and include the final $W^g$. Bob knows the resulting polynomial.
This rule takes precedence if the last position and $g$ are exhausted
together, and includes the case of an initially empty set.

Otherwise, when $g=0$, retain $X_{h,p}$ for the first remaining
position and $X_{j,0}$ for each later one. Expand every earlier
bracket using the $X$ form of \eqref{eq:bracket}. At least one
position remains, so at most $|S|-1$ brackets contribute an explicit
factor $W$. Call the count $e'$. For each $X$ choose a coefficient,
and let $\delta$ be the sum of the chosen $T$-degrees. The last factor
needed at degree $\tau$ is $A_{e',\tau-\delta}$. Values outside the
stated range vanish. These choices are precisely the convolution for
the desired coefficient. Each position supplies at most one $X$,
as claimed.
\end{proof}

\paragraph{One weight throughout.}
When a correction finishes a stage, the pair $(e',v')$ retains its
meaning for the next block. At the next use of \eqref{eq:raise}, the bit
position changes but the polynomial $W$ does not. When Bob finishes a
term the previous weight is already included in his local coefficient.
No product of past weights is needed. In particular a stage with no
selected share bits passes the old pair through unchanged.

\section{From one address to the other}\label{sec:schedule}
A server must be able to take differences at future addresses without
learning the present one. We now give an invariant for entire tables.
It distinguishes an identity at every candidate input from a second
identity needed only at the true address.

\subsection{The two table representations}
For $\cc=(c_1,\ldots,c_t)$ with $0\le c_k<M_k$ write
\[
 \Lambda_{\cc}(F)=\coef{\zz^{\cc}}\Theta(F),\qquad
 \zz^{\cc}=\prod_k Z_k^{c_k}.
\]
At a stage boundary let $\sigma=(e,v,\cc)$. For each $\sigma$ and
$u\in\F^n$ Alice and Bob store, respectively, $F_\sigma^A(u)$ and
$F_\sigma^B(u)$ in $\F[\zz,\vv]$. The representation invariant is
\begin{equation}\label{eq:all}
       \Theta(F_\sigma^A(u))=\Theta(F_\sigma^B(u))
       \qquad\text{for every $\sigma,u$}.
\end{equation}
In particular all coefficients in $\zz$ agree. Equality of the one
currently selected coefficient would be inadequate when $c_k$ changes.

Let $L_B$ denote the decoded value of all terms already completed
by Bob. This is an accounting quantity used only in the proof.
At the end of stage $s$ the value invariant is
\begin{equation}\label{eq:real}
 D(x)=L_B+\sum_{\sigma=(e,v,\cc)}
 A_{e,v}\Lambda_\cc\big(F_\sigma^A(Y_s)\big).
\end{equation}
We may use either table in \eqref{eq:real} by \eqref{eq:all}.
At $s=0$ the only nonzero table is $F_{0,0,\mathbf0}^A=
F_{0,0,\mathbf0}^B=D$, and $L_B=0$.

\subsection{Move one block}
For $i\in I_s$ let $\tau_i$ flip bit $i$ of a table argument. For
$J\subseteq I_s$ form the following table on each side, independently
for each input state.
\begin{equation}\label{eq:diff}
 F_J(u)=\left(\prod_{i\in J}(1+\tau_i)F\right)(u)
       =\sum_{R\subseteq J}F(u+\mathbf 1_R).
\end{equation}
Here $\mathbf 1_R\in\F^n$ is supported on the global positions in $R$.
Expanding the commuting operators gives
\begin{equation}\label{eq:move}
 F(Y_{s-1})=\sum_{J\subseteq I_s}a^J F_J(Y_s),
 \qquad a^J=\prod_{i\in J}a_i .
\end{equation}
Indeed $1+a_i(1+\tau_i)$ is the identity for $a_i=0$ and the flip
for $a_i=1$. The product takes $Y_s$ to $Y_{s-1}$. The servers
generate every $J$ without testing the unknown weights. The factors
$a^J$ are initially formal, and the same old $A_{e,v}$ remains outside
each table.

\subsection{Consume the selected bits}
Process the bits in $J$ in increasing order. Write $J'$ for the unread
set, initially $J$. For $i=\min J'$ use \eqref{eq:raise}. Expand the
current table in the unique multilinear basis in its argument,
\[
       F(u)=\sum_{S\subseteq\{0,\ldots,n-1\}} F_S u^S,
       \qquad F_S=\sum_{R\subseteq S}F(\mathbf1_R).
\]
This formula holds coefficientwise in the formal polynomial ring.
For fixed $S,E,\tau$, let $\beta$ be Bob's completed bit in
\cref{lem:two}. Index the corrections by $\lambda$, with $m_\lambda$
the product of their selected entries at $y=Y_s$. Equations~\eqref{eq:raise}
and \eqref{eq:recur} give
\[
 a_i A_{e,v}F_S Y_s^S
 =\bigl(\coef{T^\tau}W^E Y_s^S\bigr)F_S
 =\underbrace{\beta F_S}_{\text{completed}}
 +\underbrace{\sum_\lambda A_{e_\lambda,v_\lambda}m_\lambda F_S}_{\text{corrections}} .
\]
The factor $a^{J'\setminus\{i\}}$ is common to both parts. We process
$S$ in global order and use each server's local representation of $F_S$.

\paragraph{Terms completed by Bob.}
Bob multiplies $\beta$ by
$a^{J'\setminus\{i\}}$ and by his formal $F^B_S$. He sends the result
to the answer accumulation for $\Lambda_\cc$ described below.
All positions of $S$ have been removed. Thus no unknown coordinate
of $Y_s$ remains, and no factor for a later stage needs to be attached.
This term contributes to $L_B$ and leaves the active computation.

\paragraph{Corrections.}
Start a new table with the formal multiplier $F_S$ and the new weight
indices $(e',v')$ from the lemma. Its remaining external share factor is
$a^{J'\setminus\{i\}}$. For every candidate $u$ perform the following
operations for the selected entries, in order.
\begin{enumerate}
\item For an entry $y_h$, multiply the new table by $u_h$.
\item For a raw entry $B_{\bar h}$ in block $k$, take $c=c_k$ and
$r=r_k$, $M=M_k$. For every $q,\ell,c'$ of \eqref{eq:absorb}, replace
$c_k$ by $c'$ and multiply both tables by
\begin{equation}\label{eq:outer}
       G(u^{(k)})=\coef{Z_k^{M\bar h+c-\ell-c'}}
                      U_{u^{(k)}}(Z_k)^{M-1-q}.
\end{equation}
Also multiply each formal table by its own local factor from
Section~\ref{sec:fixed}, using the selected row and $q,\ell$.
\end{enumerate}
Sum all terms with the same new indices. Keep $\cc$ updated between
successive entries. Repeat with the next bit of $J'$ until none remains.
Sum the surviving tables over $J$ into the next boundary array.
For $J=\varnothing$ this adds the original input array directly.

\begin{lemma}\label{lem:corr}
The stage transition preserves \eqref{eq:all} and \eqref{eq:real}.
Along a surviving path the total number of formal factors for block $k$
is at most $d_k=nr_k$.
\end{lemma}
\begin{proof}
Each stage reads at most $r_s$ share bits. On any one correction a
multilinear input monomial uses at most $r_k$ positions of block $k$,
each supplying at most one raw entry. The total is at most
$r_k\sum_s r_s=d_k$. Hence each application of \cref{lem:absorb}
meets its degree conditions, including the new factor.

Differencing, multilinear expansion and addition commute with $\Theta$.
The multipliers $u_h$ and $G(u^{(k)})$ are identical at both servers
for \emph{every} candidate $u$. Each pair of new formal factors agrees
under $\Theta$, which is fixed independently of $u$. These facts prove
\eqref{eq:all} after each completed correction, even for unrelated
candidate addresses. This argument applies to sums of polynomials.
The two servers need never match individual formal coefficients.

For the value invariant first apply \eqref{eq:move}. During a fixed $J$
the active terms in \eqref{eq:real} now have the additional multiplier
$a^{J'}$ and are evaluated at $Y_s$. At this true argument the first
entry rule restores $y_h$, and \eqref{eq:outer} is exactly the outer
coefficient in \eqref{eq:absorb}. Summing over the updated indices
therefore restores multiplication by the chosen raw bit. Extraction
in other blocks commutes with this identity. Inducting on the entries
of the correction restores their product. Together with the completed
terms this gives the old value by \cref{lem:two} and \eqref{eq:raise}.
Removing $i$ and then summing over $J$ establishes \eqref{eq:real}.
\end{proof}

\subsection{Answers and decoding}\label{sec:answers}
After stage $t$, Alice knows the final argument $Y_t=z$.
She uses her surviving formal tables at $z$ and retains $(e,v)$.
Bob has collected terms at their respective stopping times. Both
servers use the following rule for a formal polynomial $F$ and $\cc$.
A monomial $\prod_k Z_k^{h_k}V_k^{j_k}$ contributes its coefficient to
the reply position indexed by all $(j_k,\nu_k)$, where $\nu_k=c_k-h_k$.
Omit the term if any $\nu_k<0$ or $\nu_k>(r_k-1)j_k$.
This is the coefficient identity
\begin{equation}\label{eq:decode}
 \Lambda_\cc(F)=
 \sum_{\mathbf h,\mathbf j}
 \coef{\zz^{\mathbf h}\vv^{\mathbf j}}F
 \prod_{k=1}^t \coef{Z_k^{c_k-h_k}}U_{x^{(k)}}^{j_k}.
\end{equation}
The client supplies the product of coefficients in \eqref{eq:decode}
and, for Alice's positions, the additional factor $A_{e,v}$. All additions
are XORs. The client sums the weighted replies. Since the weights in
Bob's answer have no stage index, all his stopping times use the same
positions. By \cref{lem:corr} the result is $D(x)$ for every choice of
coins. Each operation on table entries is linear in the old entries
for fixed queries. This proves both linearity assertions.

\paragraph{Optional opposite-query weights.}
One can also realize the more restrictive form of
\cite[equation (2)]{Bog}. Before accumulating answers Alice replaces
$V_k$ by $V_k+U_{z^{(k)}}$ and Bob replaces it by $V_k+U_{a^{(k)}}$.
For Alice's reply the client now substitutes $U_{a^{(k)}}$, and for
Bob's it substitutes $U_{z^{(k)}}$. Both compositions equal
\eqref{eq:theta}. Alice's additional weight depends only on $a$.
The local shifts preserve the weighted degree bound and cost
$(n+1)^{O(t)}$ per polynomial. Encoding each row by basis coordinates
makes both queries uniform bit strings, related by a permutation for
each fixed $x$, since either query determines all the coins given $x$.

\Needspace{21\baselineskip}
\section{Evaluating an answer on the full database}\label{sec:cost}
Each server runs Algorithm~\ref{alg:evaluate} locally. The current table
is $\mathsf{Work}$, and $H$ accumulates the next stage by bitwise XOR.

\begin{algorithm}[H]
\caption{Evaluating one server's reply}\label{alg:evaluate}
\small
\begin{algorithmic}[1]
\State Initialize $F$ with the padded database and the local reply array with zeros.
\For{$s=1,\ldots,t$} \textbf{set} $H\gets 0$
  \For{each $J\subseteq I_s$} \textbf{set} $\mathsf{Work}\gets\prod_{i\in J}(1+\tau_i)F$
    \For{each $i\in J$ in order} convert $\mathsf{Work}$ to monomial coefficients.
      \State Bob accumulates completed terms into his shared reply array.
      \State Replace $\mathsf{Work}$ by its correction table, one block at a time.
    \EndFor
    \State $H\gets H+\mathsf{Work}$, including when $J=\varnothing$.
  \EndFor
  \State $F\gets H$
\EndFor
\State Alice adds $F(z)$ as in \eqref{eq:decode}. Each server returns its reply array.
\end{algorithmic}
\end{algorithm}

\subsection{Local transition}
For each $J$, compute \eqref{eq:diff} in at most $b$ passes over a copy
of $F$. Before consuming a bit, convert $\mathsf{Work}$ to monomial
coefficients. For each of the $n$ bit positions, add the entries with
that bit zero into the corresponding entries with it one. These passes
implement the subset sum for $F_S$.

Run the two stopping rules separately from the beginning of the scan.
For a correction, encode $S_k=S\cap I_k\subseteq I_k$ by its $r_k$-bit
indicator vector. At the entrance to block $k$, the array is indexed by
\[
       (u^{(<k)}, S_k,S_{k+1},\ldots,S_t,\gamma).
\]
Here $\gamma$ includes $(e,v,\cc)$, one monomial coordinate
$(h_k,j_k)$ per block of the formal polynomial, and the control
information described below. For each fixed candidate block $w$
the computation on $S_k$ defines a binary matrix entry
$K_k(S_k,w;\gamma,\gamma')$ by summing the local transitions.
Fix the outer indices $(u^{(<k)},S_{>k})$ and suppress them in the
incoming and outgoing arrays. The update is
\begin{equation}\label{eq:contract}
 \mathsf{Out}(w,\gamma')=
 \sum_{S_k,\gamma}\mathsf{In}(S_k,\gamma)\,K_k(S_k,w;\gamma,\gamma').
\end{equation}
We may discard $S_k$ because $u_h$ and \eqref{eq:outer} depend only
on $w$, and the local factors use only the query and this block.
Subsequent operations are linear, so distributing \eqref{eq:contract}
recovers the path sum. An empty $S_k$ copies the value to each $w$
with unchanged state.

\paragraph{Computing the entries.}
Inside the block, fix $S_k,w$ and an incoming register. Use a table
of partial sums by current position, remaining power $g$, row number $p$,
target degree $\tau$, accumulated $T$-degree $\delta$, explicit power
count $e'$, and a flag for a retained position. Include the current
formal coordinates and extraction indices. All these registers other
than the block coordinates take polynomially many values jointly.

For a position in $S_k$ with $g>0$, either advance $p$ or remove the
position as in \eqref{eq:recur}. On removal, select one of the two
summands of the bracket, increment $e'$ if it includes $W$, and choose
one coefficient of the $X$ entry. Accumulate its degree in $\delta$
and apply the corresponding entry rule of \cref{sec:schedule}.
A choice with $\delta>\tau$ can be discarded. Multiplication by a
formal factor expands just that one factor and updates the current
monomial coordinate. With $g=0$, retain the first unremoved position
at its current $p$, record that a position was retained, and scan all
later positions at $p=0$. Accept only if this flag is set at the end.
Return $(e',\tau-\delta)$ if it is in range.

Each path decreases $g$ at most $E_0$ times and scans at most $n$
positions after $g$ reaches zero. Process states in this order, summing
incoming values before expanding a state. Each step has polynomially
many choices, and ordinary convolution computes $G(w)$ in polynomial
time. Thus each $K_k$ entry costs $(n+1)^{O(t)}$ operations regardless
of the number of paths.

\paragraph{Bob's completed terms.}
Bob uses the $\widehat X$ brackets, tracks their accumulated degree and
rejects paths retaining a position. He includes the unread share bits
and the coefficient of $W^g$ at the residual degree. An empty monomial
succeeds immediately. Simultaneous exhaustion gives $W^0=1$. This scan
omits the output address, since summing identical values over all
addresses would cancel them in characteristic two.

\subsection{Counting operations and storage}
At a block boundary the prefix indices use $\sum_{j<k}r_j$ bits and
the remaining monomial indices use $\sum_{j\ge k}r_j$ bits. They total
$n$. Within \eqref{eq:contract} the new block $w$ adds $r_k\le b$ bits.
There are $t$ triples $(c_k,h_k,j_k)$ with
$c_k<M_k$, $h_k\le r_kd_k$ and $j_k\le d_k$. The remaining registers
contribute only a fixed polynomial. Iterating over both the input and
output register ranges still costs $(n+1)^{O(t)}$.

A pass for one $J$ uses at most $2^{n+b}(n+1)^{O(t)}$ records.
Sorting by next index and XORing equal-key values avoids assuming
constant-time hash table access. The record length and the logarithm
of the record count are $O(n+b+t\log(n+1))$, so comparison sorting
adds only a polynomial bit cost per record. Each of the $t$ stages
uses polynomially many passes per $J$ and at most $2^b$ subsets $J$.
Reusing space across these subsets proves the time and space bounds
in \cref{thm:trade}.

\subsection{Communication and client work}
There are $E_0(nE_0+1)=O(n^5)$ labels for each type and block.
The row in block $k$ has length
\[
 r_k+M_k(r_kM_k+1)(r_k+1)=O(n^2r_k^6),
 \qquad M_k\le 2nr_k^2 .
\]
Since $\sum_k r_k^6\le n^6$, both types, queries and shares together
cost $O(n^{13})$ upload bits. The client can sample a row by Gaussian
elimination or by the following linear projection. Start with independent
uniform bits in all slots and set $P_{0\ell}=0$ for all $\ell$. For
each $q$, let $H$ be the discrepancy in the equation for $Q_q$ in
\eqref{eq:space}. Add $\coef{Z^\ell}H$ to the constant term of
$Q_{q\ell}$ for $\ell<rM$. Add the remaining $r$ bits, starting at
degree $rM$, to the corresponding coefficients of $Q_{q,rM}$.
Since $\deg H<rM+r$, the update cancels $H$. This linear map fixes every
valid row, so all its fibers over $\K_k$ have the same size. Sampling
and translating the rows take polynomial time.

Equation~\eqref{eq:decode} uses $j_k\le d_k$ and
$0\le\nu_k\le(r_k-1)j_k\le r_kd_k$.
The degree test is essential since $c_k<M_k$ alone would give a
larger index range. Bob sends at most $R$ bits and Alice sends at
most $(n+1)(n^2+1)R$ bits. Both use fixed lengths with zero padding.
The client precomputes coefficient lists by polynomial multiplication
and uses $O(t+1)$ field operations per reply bit. Since $d_k=nr_k$
and $r_k\le n$, each block contributes at most
\[
 (d_k+1)(r_k d_k+1)\le(n^2+1)(n^3+1)\le(n+1)^5 .
\]
Multiplying over the blocks gives $R\le(n+1)^{5t}$ and proves
\cref{thm:trade}.

\begin{proof}[Proof of \cref{thm:main}]
Set $q=\lceil 1/\eps\rceil$, $t_0=2q+1$ and $t=\min(n,t_0)$.
Then $t_0\le 5/\eps$. For $n\ge t_0$ we have $2/t<1/q\le\eps$ and
\[
 2^{n+2b}(n+1)^{O(t)}
 \le 4\cdot 2^{(1+2/t)n}(n+1)^{O(t)}
 =O_\eps(N^{1+\eps}).
\]
Here $2^n<2N$ and the fixed polynomial in $n$ is absorbed by the
positive gap $\eps-2/t$. Smaller $n$ are covered by increasing the
constant. The communication and client estimates follow from
\cref{thm:trade}. Privacy follows from \cref{lem:privacy} and correctness
and linearity from \cref{sec:answers}.
\end{proof}

\subsection{Why the block matters}
The outer coefficient in \eqref{eq:outer} can read a bit different
from the position being processed. For $r=2$, take $\bar h=1$,
$c=c'=0$, $q=M-2$ and $\ell=M$. The coefficient is
$\coef{Z^0}U_u=u_0$. A valid row with just
$Q_{M-2,M}=1$ and $P_{M-1,M}=1$ nonzero satisfies \eqref{eq:space}
and makes the chosen factor one. A bitwise scan that has forgotten
$u_0$ cannot evaluate this transition from $u_1$ alone.

One might try switching the address one bit at a time inside a block.
For a proper nonempty prefix, fix $z=0$. To obtain the mixed encoding
from $V=U_x$ by a polynomial in $Z,V$, Alice would have to keep only
the suffix of $x$. Choose $i$ in the prefix and $j$ in the suffix.
At $Z=1$ both $x=0$ and $x=\mathbf e_i+\mathbf e_j$ give $V=0$,
but their required suffix encodings are different. This excludes that
particular polynomial representation. Neither observation is a general
lower bound on communication or time.

\section{Formal verification and scope}\label{sec:scope}
The Lean~4 development treats every $N\ge2$ and $1\le t\le n$.
The same four messages enter the correctness, privacy and cost statements.
Correctness holds for each raw random tape. Privacy compares the sums of
an arbitrary observation of one query over all equally likely tapes.

\begin{center}
\small\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.12}
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
Selected modules & Statements checked\\
\midrule
\code{Sampling}, \code{TapeSampling} & Uniform projection onto the row spaces and privacy of the packed queries.\\
\code{Merge}, \code{Paths}, \code{Transport} & Absorption, the two stopping rules and substitution along corrections.\\
\code{StageCuts}, \code{Weighted} & Both invariants at every stage boundary, factor counts and weighted degrees.\\
\code{Retrieval}, \code{Execution} & Padded databases, equality of reply vectors, both decoders and both linearity claims.\\
\code{GroupSchedule}, \code{ServerSpace} & Local grouping costs and storage under serial reuse.\\
\code{Theorems} & \code{Paper.main} and \code{Paper.tradeoff} give the bounds of \cref{thm:main,thm:trade} in the model below.\\
\bottomrule
\end{tabularx}
\end{center}

\paragraph{Evaluation order.}
For a fixed query and one reply coordinate, the checked evaluator propagates
the corresponding linear functional backwards. It applies the transposes
of the block maps in reverse order and takes a final inner product with
the database. Bob's completed terms enter at their own stages.
This yields the same replies as Algorithm~\ref{alg:evaluate}. Repeating
the calculation for every reply bit costs a factor of at most
$(n+1)^{O(t)}$. A local scan may enumerate the full rectangle of
coefficient indices, including entries whose masks vanish.

\paragraph{Cost model.}
Lean counts binary XOR and AND gates, charges for comparing and grouping
local register labels, and bounds the number of live bits under serial
reuse. For $g$ charged operations and $\ell$ reserved bits it allows
$8+6\lceil\log_2(g+\ell+1)\rceil$ bits per record, with $g+\ell+1$
records for time and $\ell+1$ for space. The public wiring is fixed
by the dimensions. Generating the wiring and sorting the records of
the forward algorithm are outside this formal model. Section~\ref{sec:cost}
gives the separate bit-operation argument for the forward algorithm.

\paragraph{Small-instance validation.}
For $(n,t)\in\{(1,1),(2,1),(2,2),(3,2),(4,2)\}$, both the \mbox{standard} decoder
and the opposite-query variant of Section~\ref{sec:answers} recovered
$D(x)$ in all 23 query trials. The stage invariants and degree bounds held.
Direct expansion matched both servers' tables and replies in 39 cases
at $(2,2)$ and $(3,2)$. At $n=4$ we tested all unit databases with sparse
rows and monomials of degree at most two with fully sampled rows.
These checks do not measure performance at scale.

\clearpage
\markboth{References}{References}
\phantomsection\addcontentsline{toc}{section}{References}
\begingroup
\renewcommand{\markboth}[2]{}

\endgroup
\phantomsection\addcontentsline{toc}{section}{AI disclosure}
\section*{AI disclosure}
\small
The author set the research goals. In January 2027, the author used
OpenAI Codex
to develop the blockwise evaluation algorithm, carry out the mathematical
derivations, write and run the experimental code, write the Lean~4 proofs,
and prepare the manuscript. The author proposed the test cases and guided
revisions to the exposition and formatting. The Lean~4 kernel verified
the protocol and resource bounds described in Section~\ref{sec:scope}.
The author oversaw the project and takes full responsibility for the
accuracy of the paper. All cited constructions and prior results are
due to their respective authors.

\end{document}